\documentclass[a4paper,11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=27mm,top=26mm,bottom=26mm,footskip=13mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,59,89}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Counting optimal solutions to the Tower of Hanoi},pdfauthor={Atsuki Sato}}
\usepackage{fancyhdr}
\newtheoremstyle{result}{7pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{ink}}{.}{0.6em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\step}[1]{\par\smallskip\noindent{\sffamily\bfseries #1}\quad}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\poly}{\operatorname{poly}_p}
\newcommand{\lgp}{\log_2}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\pfend}{\unskip\nobreak\hfill\(\square\)\par}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink}Counting optimal solutions to the Tower of Hanoi\par}
  \vspace{0.5em}{\large Atsuki Sato\par}
\end{center}

\begin{abstract}
For every number of pegs $p\ge3$, the Frame–Stewart strategy is known to
transfer a tower of $n$ disks between two fixed pegs in the minimum
number of moves. We count the move sequences that attain this minimum.
For $p=3$ there is only one. For each fixed $p\ge4$, we show that the
binary logarithm of their number has order
$n^{(p-4)/(p-2)}\,2^{((p-2)!\,n)^{1/(p-2)}}$. Divided by an explicit
function of this order, the logarithm does not converge. Its lower and
upper limits are constants $A$ and $C$ that do not depend on $p$, with
$0.948107 < A \le 0.948108$ and $2.301503 < C \le 2.301504$. The proof
combines an exact recurrence for four pegs with a bound on how the moves
of different groups of disks interleave for more pegs. The numerical
bounds and a discretized form of the limits are verified in Lean.
\end{abstract}

\noindent
Fix a source $S$ and a distinct destination $D$ among $p$ labeled pegs.
Number the $n$ disks from smallest to largest. A move takes the top disk
of one peg to an empty peg or onto a larger disk. Write $T_p(n)$ for the
minimum number of moves from the tower on $S$ to the tower on $D$, and
$P_p(n)$ for the number of distinct move sequences of that length.
Set $T_p(0)=0$ and $P_p(0)=1$.

\begin{theorem}[Universal constants]\label{thm:main}
For $p\ge4$ and $n\ge1$, put
\[
 x=((p-2)!\,n)^{1/(p-2)},\qquad
 f_p(n)=\frac{x^{p-4}2^{\,x-(p-3)/2}}{(p-4)!}.
\]
There exist constants $A,C$ such that for every fixed $p\ge4$,
\[
 \boxed{\displaystyle
 \liminf_{n\to\infty}\frac{\lgp P_p(n)}{f_p(n)}=A,\qquad
 \limsup_{n\to\infty}\frac{\lgp P_p(n)}{f_p(n)}=C.}
\]
The same constants satisfy
\[
 \boxed{\begin{aligned}
  0.948107&<A\le0.948108,\\
  2.301503&<C\le2.301504.
 \end{aligned}}
\]
\end{theorem}

In particular, since $0<A<C<\infty$, for each fixed $p\ge4$
\[
 \lgp P_p(n)=\Theta_p\!\left(n^{(p-4)/(p-2)}\,2^{((p-2)!\,n)^{1/(p-2)}}\right),
\]
and $\lgp P_p(n)/f_p(n)$ has no limit as $n\to\infty$.

Frame and Stewart~\cite{frame,stewart} proposed recursive strategies
for transferring a tower. Bousch~\cite{bousch} proved optimality for
four pegs. We use agolkjaoi's Lean proof of the Frame--Stewart formula
for the minimum length with $p\ge3$ pegs~\cite{fs}.
For four pegs, Behrstock~\cite{oeis} tabulated the number of shortest
transfers for $1\le n\le11$. Parisse~\cite[Corollary~5.4 and Remark~5.5]{parisse}
counted sequences of subtower sizes in an iterative four-peg algorithm.
For eight disks there are three such sequences, while $P_4(8)=11698$.

Counting these transfers requires tracking how moves of different
groups of disks interleave.
For example, with four pegs and ten disks, the unique optimal split
separates the six smallest disks from the four largest. Moving the
small tower aside, transferring the large tower, and then restoring
the small tower gives $2P_4(6)^2=648$ solutions. Including all legal
interleavings gives $P_4(10)=2178$ (Section~\ref{sec:compute}).

We first show that for sufficiently many disks every shortest transfer
decomposes into three shortest transfers. For four pegs we count
the interleavings exactly. For more pegs we bound the number of bits
needed to specify them and show that this cost vanishes under the
normalization in Theorem~\ref{thm:main}.

\section{Minimum lengths and optimal splits}\label{sec:dist}
Write $[j]=\{1,\ldots,j\}$ and $F_p(n)=\lgp P_p(n)$. For $h\ge3$ and $k\ge0$, put
\[
 N_h(k)=\binom{k+h-3}{h-2},\qquad
 W_h(k)=N_h(k+1)-N_h(k)=\binom{k+h-3}{h-3}.
\]
We call the closed interval $[N_h(k),N_h(k+1)]$ stage $k$.
The optimality of the Frame--Stewart numbers \cite{fs} and their explicit formula \cite[Theorem~2.5]{km} give $T_3(n)=2^n-1$ and
\begin{align}
 T_p(n)&=\min_{0\le u<n}\{2T_p(u)+T_{p-1}(n-u)\}
       \qquad (p\ge4,\ n\ge1),\label{eq:fs}\\
 T_h(i)-T_h(i-1)&=2^k\qquad (N_h(k)<i\le N_h(k+1)).\label{eq:diff}
\end{align}
Allowing $u=0$ adds the candidate $T_{p-1}(n)$, which cannot improve on $T_p(n)$ since one can leave a peg unused.

Let $\Gamma_h(l)$ be the minimum length of a sequence that moves each of $l$ disks at least once on $h$ pegs, with both endpoint configurations unrestricted.
For $l\ge h-1$, the theorem \texttt{Hanoi.grosu\_exact} in \cite{fs}
gives $4\Gamma_h(l)=T_h(l)+2h-1$.
We use only
\begin{equation}\label{eq:gamma}
 \Gamma_h(l)\ge T_h(l)/4.
\end{equation}
For $l<h-1$ this follows from $\Gamma_h(l)\ge l$ and $T_h(l)\le2l$.

Set $q=p-1$. Suppose $k\ge1$ and $n=N_p(k)+r$ with $0\le r\le W_p(k)$.
We recover the domain theorem of Klav\v{z}ar and Milutinovi\'c~\cite[Theorem~2.7]{km}
by merging the two sequences of differences. The minimizers in \eqref{eq:fs} are precisely the splits
\begin{equation}\label{eq:split}
 \begin{gathered}
 u=N_p(k-1)+i,\qquad n-u=N_q(k)+j,\\
 i+j=r,\qquad 0\le i\le W_p(k-1),\quad 0\le j\le W_q(k).
 \end{gathered}
\end{equation}
Indeed, the two sequences of first differences of $2T_p$ and $T_q$ are nondecreasing.
An optimal split takes the $n$ smallest differences from their union, counting multiplicities and taking a prefix of each sequence.
There are $N_p(k-1)+N_q(k)=N_p(k)$ differences below $2^k$, including the first difference of $T_q$.
The remaining $r$ terms can be chosen from the $W_p(k-1)+W_q(k)=W_p(k)$ differences equal to $2^k$.
Any other split omits a term below $2^k$ or takes one above $2^k$.
Since all terms are powers of two, its cost exceeds the minimum by at least $2^{k-1}$.

Let $H_h(l)$ be the minimum number of moves needed to start with a tower of $l$ disks on one peg and clear both that peg and a second specified peg, using $h$ pegs. Then
\begin{equation}\label{eq:half}
 H_h(l)=(T_h(l+1)-1)/2.
\end{equation}
Place a new largest disk under the tower, clear the two pegs of all smaller disks, and move the largest disk between them.
Retrace the clearing sequence in reverse with the names of the two pegs exchanged.
Conversely, any tower transfer requires at least $H_h(l)$ moves before the first move of the largest disk and at least as many after its last move, by reversal and peg symmetry.
Thus in every shortest solution the largest disk moves exactly once, directly to the destination.
See also Aumann et al.~\cite[Theorem~2.4]{aumann} for paths with a tower at either endpoint.
The first half and the reversed second half are both shortest clearing sequences.

Summing \eqref{eq:diff} gives, for fixed $h$,
\begin{equation}\label{eq:scale}
 \begin{aligned}
 T_h(N_h(k)+r)&=\Theta_h(k^{h-3}2^k)
       &&(k\ge1,\ 0\le r\le W_h(k)),\\
 \lgp T_h(l)&=((h-2)!\,l)^{1/(h-2)}+O_h(\lgp(l+1))
       &&(l\ge1).
 \end{aligned}
\end{equation}
Stage $k-1$ alone gives the first lower bound. For the upper bound, use $W_h(j)\le W_h(k)$ for $j\le k$ and sum a geometric series.
The second estimate follows since $((h-2)!\,l)^{1/(h-2)}=k+O_h(1)$ throughout stage $k$.

We also need a bound on the distance between arbitrary configurations of $l$ disks.
Starting with a tower, place the disks in their prescribed positions from largest to smallest.
Whenever the next disk must move, first transfer the tower above it to a third peg.
The disks already placed are larger and do not obstruct these moves.
Each step costs at most $T_h(l)+1$ moves, so routing through a tower connects any two configurations in at most $2l(T_h(l)+1)$ moves.

\section{Decomposing shortest solutions}\label{sec:struct}
Projecting a sequence onto a set of disks means deleting all other disks and their moves.
Projection preserves legality.
We write $\poly(k)$ for a polynomial upper bound that may depend on $p$ and may vary between occurrences.

\begin{lemma}\label{lem:struct}
Fix $p\ge4$ and let $n$ be sufficiently large.
For every shortest solution there are a minimizing split $m$ in \eqref{eq:split} and an auxiliary peg $Y$ with the following properties.
When the largest disk moves, $Y$ holds exactly $[m]$.
The two halves projected onto $[m]$ are shortest solutions from $S$ to $Y$ and from $Y$ to $D$, respectively.
The entire sequence projected onto the remaining $n-m$ disks is a shortest solution on the $q$ pegs other than $Y$.
\end{lemma}

\noindent{\sffamily\bfseries Proof.}\quad
Write $n=N_p(k)+r$ with $0\le r\le W_p(k)$, and let $L$ be the
$H_p(n-1)$ moves before disk $n$ moves. We work on $[n-1]$ throughout
this clearing. Among the bottom disks of the occupied pegs at the
end of $L$, choose the smallest, say $m$ on peg $Y$.
Put $b=n-m$ and $B=\{m+1,\ldots,n-1\}$.
No disk in $B$ visits $Y$. Indeed, let $v$ be the largest disk ever
to visit $Y$ during $L$. After its first arrival we can keep $v$
there, since no larger disk uses that peg and the smaller disks can
move over $v$. Deleting any later moves of $v$ would still clear $S,D$.
Minimality therefore forces $v$ to stay, so $v=m$.

Call the $q$ pegs other than $Y$ the outside pegs. The projection
onto $B$ clears $S,D$ on these pegs. If $[m]$ ever forms a tower on
$Y$ during $L$, then
\[
 H_p(n-1)=|L|\ge T_p(m)+H_q(b-1)\ge H_p(n-1)
\]
by \eqref{eq:fs} and \eqref{eq:half}. Equality forces $m$ to be
optimal, both projections to be shortest, and $[m]$ to stay on $Y$
thereafter. Suppose, for a contradiction, that the tower never forms.

\step{The first move of disk $m$.}
By \eqref{eq:half} and \eqref{eq:scale}, $H_q(b-1)\le H_p(n-1)$
gives $b\le(1+o(1))N_q(k)$ and hence $m\sim n$. We also have
\begin{equation}\label{eq:b}
 b\ge N_q(k)/8
\end{equation}
for sufficiently large $k$. Indeed, let $L'$ be the part of $L$
strictly after the first move of $m$. That move and its predecessors
cost at least $H_p(m-1)+1$, and all of $B$ are still on $S$.
Every smaller disk must move in $L'$. At the start of $L'$ it is
on a peg distinct from $S$ and the peg receiving $m$. This peg has
no disk of label at least $m$, and none can arrive while the smaller
disk remains there. If it stayed, the final bottom disk on that peg
would be smaller than $m$. Thus \eqref{eq:gamma} gives
\[
 H_p(n-1)\ge H_p(m-1)+1+T_p(m-1)/4.
\]
By \eqref{eq:half} and $T_p(n)-T_p(m-i)\le(b+i)2^k$ for $i=0,1$,
\[
 3b+1\ge 2^{-k}T_p(n)\ge N_q(k)/2.
\]
The last inequality counts stage $k-1$ alone, of width
$W_p(k-1)=N_q(k)$. This proves \eqref{eq:b}.

\step{Partitioning the path at two time scales.}
Put $h=k-1$, $d=\floor{h/(1024q)}$, and set
\[
 \begin{array}{ll}
 R=N_p(h-8d), & R_0=N_p(h-20d),\\
 J=N_q(h-36d), & U=N_q(h-20d).
 \end{array}
\]
For large $k$ we have $J<R<m$ and $b+J\ge N_q(h+4d)$. Indeed,
$m\sim n$ gives the first assertion, and
\[
 \frac{J}{N_q(h+4d)}\longrightarrow
 \left(1-\frac{40}{1024q+4}\right)^{q-2}>\frac{15}{16}.
\]
Consequently $N_q(h+4d)-J\le J/15\le b$ by \eqref{eq:b}.

For a configuration $z$ of $L'$ let $V_a(z)$ comprise the disks
$a<i\le m$ outside $Y$. We allow a bounded number of cuts in $L'$
and partition each resulting piece into intervals of at most
$2^{h-10d}$ moves, taking the full length whenever possible.
By \eqref{eq:gamma} and \eqref{eq:scale}, some disk of $[R]$ is
stationary throughout each interval. If it is outside $Y$, its peg
is unused by moves of $B$. Otherwise it is on $Y$, so $V_R$ is
constant throughout the interval. In this case select the interval
if it contains a configuration $w$ with $|V_{R_0}(w)|\le U$,
including either endpoint.

If no such $w$ exists, subdivide that interval in the same way into
parts of at most $2^{h-22d}$ moves. Each part has a stationary disk
of $[R_0]$. If that disk is on $Y$, then $V_{R_0}$ is constant on
the part and has more than $U$ members. Some member is stationary
by \eqref{eq:gamma} on the $q$ outside pegs, since
$2^{h-22d}<T_q(U)/4$. Hence every unselected interval, after any
subdivision, has a stationary disk of $[m]$ outside $Y$.
As $|L'|\le\poly(k)2^h$, the counts satisfy
\begin{equation}\label{eq:number}
 \begin{aligned}
 \#\{\text{selected intervals}\}&\le\poly(k)2^{10d},\\
 \#\{\text{all intervals}\}&\le\poly(k)2^{22d}.
 \end{aligned}
\end{equation}

\step{Two projections with disjoint costs.}
Adjoin $j\le J$ disks smaller than all of $B$ to the outside
projection, retaining every move of $B$. On a selected interval
with $|V_R|\ge j$, let the added disks follow any $j$ members of
$V_R$ in order of relative size. This is legal by projection.
In an unselected interval park all $j$ on the peg of the
stationary outside disk. At the boundaries rearrange the added disks
as needed, holding $B$ fixed. They can start on $S$ and finish on a
peg other than $S,D$. By the distance bound in Section~\ref{sec:dist},
\eqref{eq:scale} and \eqref{eq:number}, these rearrangements cost
at most $\poly(k)2^{22d}2^{h-36d}=o(2^k)$ in total.

On any piece where we also need the projection onto $[m-1]$ on
$p$ pegs, keep that projection unchanged in unselected intervals.
In each selected interval retain only the moves of $[R]$. Hold the
disks $R<i<m$ at their initial positions up to $w$ and at their
final positions afterwards. To join the two configurations at $w$,
gather $[R_0]$ on $Y$, rearrange the disks $R_0<i<m$ outside $Y$
on the $q$ outside pegs, and undo the gathering. The rearrangement
involves at most $U$ disks because $V_R$ is constant. It puts
the disks $R<i<m$ in their final positions and returns every disk
$R_0<i\le R$ involved to its position at $w$. The moves of
$[R]$ are legal regardless of the positions of larger disks.
This preserves both endpoints of the interval at a total extra cost
over all selected intervals of at most
$\poly(k)2^{10d}2^{h-20d}=o(2^k)$. The two paths now charge
disjoint sets of original moves.

\step{Minimizing the number of disks outside $Y$.}
Let $t$ be the minimum of $|V_R|$ over all configurations of $L'$,
and let $z$ be the first attaining it. If $t\ge J$, the outside
construction with $j=J$ gives $H_q(b+J-1)\le |L'|+o(2^k)$.
This is impossible by $b+J\ge N_q(h+4d)$,
\eqref{eq:half} and \eqref{eq:scale}. Thus $t<J$.
Set $j=\max\{1,t\}$.

If $m$ starts $L'$ on $Y$, let $a$ be this initial configuration.
Otherwise let $a$ be the configuration just before $m$ first arrives
on $Y$. At $a$, the disks $[m-1]$ avoid $Y$ and the peg from which
$m$ moves to $Y$.
Cut $L'$ at $a$ and $z$, in whichever order they occur. Use the
outside construction throughout and the second projection only
between these two cuts. For $t>0$ every selected interval supplies
$j$ disks. For $t=0$ every selected interval before $z$ still supplies
one disk, since $V_R$ is constant there and first becomes empty at
$z$. Also $m$ is on $Y$ at $z$, so $a$ is no later than $z$.

In this last case only the outside path is needed after $z$.
Keep its single added disk on a peg occupied by some disk of $[m]$
outside $Y$. Such a peg always exists by the assumption that the
tower never forms. A move of $B$ cannot touch that peg. After any
move of $[m]$, the added disk needs at most one move to maintain
the condition. Entering and leaving this part costs at most two
more moves.

At $z$ choose $m-1-t$ disks of $[m-1]$ outside the set $V_R(z)$.
All chosen disks larger than $R$ are on $Y$. Project the path
between $a$ and $z$ onto these disks and read it from $z$ to $a$.
Gathering the chosen disks of $[R]$ on $Y$ costs at most
$\poly(k)2^{h-8d}=o(2^k)$. Prepending the reverse of this gathering
gives a clearing from a tower on $Y$. Adding the costs of the two
clearings and the prefix through the first move of $m$ gives
\begin{equation}\label{eq:charge}
 H_p(m-1)+1+H_p(m-1-t)+H_q(b+j-1)\le H_p(n-1)+o(2^k).
\end{equation}

\step{The contradiction.}
Using \eqref{eq:half}, we can rewrite \eqref{eq:charge} as
\[
 T_p(m)+T_p(m-t)+T_q(b+j)\le T_p(n)+o(2^k).
\]
Take any minimizing split $u$ in \eqref{eq:split}. By \eqref{eq:diff},
$T_p$ has a supporting line of slope $2^{k-1}$ at $u$ and $T_q$ has
one of slope $2^k$ at $n-u$. Applying the first lower bound twice
and the second once gives
\[
 T_p(m)+T_p(m-t)+T_q(b+j)
 \ge T_p(n)+(2j-t)2^{k-1}.
\]
Since $2j-t\ge1$, these bounds contradict each other for large $k$.

Thus the tower forms. Applying the same argument to the reversed
second half gives the same split, since at the central move $Y$ holds
disk~$1$ and its bottom disk is $m$. The two projections onto $B$,
together with the central move, have length $2H_q(b-1)+1=T_q(b)$
on the $q$ outside pegs.\pfend

Aumann et al.~\cite[Conjecture~3]{aumann} conjectured that for
$n\ge\binom{p}{2}$ each stack at the move of disk $n$ consists of
consecutively numbered disks. Lemma~\ref{lem:struct} implies this property
for each fixed $p$ and all sufficiently large $n$. Indeed, the stack
on $Y$ is $[m]$, and the projected transfer has
$n-m\ge N_{p-1}(k)\to\infty$ disks. Induction on $p$ applies to
this transfer at the same central move, starting with the unique
three-peg solution. This argument does not establish the conjectured
threshold $\binom{p}{2}$.

\section{The four-peg recurrence}\label{sec:compute}

Put $\Delta_k=N_4(k)=k(k+1)/2$ and $\nu(n)=\max\{j:\Delta_j\le n\}$.
For $n\ge10$ write $k=\nu(n)$ and take $\mathcal B_n=\{k\}$ if
$n=\Delta_k$ and $\mathcal B_n=\{k,k+1\}$ otherwise.
By \eqref{eq:split}, these are the possible sizes of the large group.
To count transfers, we record when each large disk can move.

\step{Marked transfers.}
A letter is an unordered pair of pegs. For a word $W=W_1\cdots W_l$,
let $M_n(S,D;W)$ count shortest transfers from $S$ to $D$ together with times
\[
 0\le t_1\le\cdots\le t_l\le T_4(n)
\]
such that after $t_i$ moves all disks lie on pegs in $W_i$. Either peg
may be empty. In particular $M_n(S,D;\varnothing)=P_4(n)$.

For $n\ge10$ take $b\in\mathcal B_n$, $m=n-b$, and let $Y$ be one of
the two auxiliary pegs and $Z$ the other. The large group has a unique
three-peg transfer. The move of its largest disk forces every other
disk of that group onto the sole spare peg, so uniqueness follows
by induction on the two shorter transfers. Let $\Omega_b(S,D,Y)$
consist of the first $2^{b-1}-1$ letters $\{Y,o_i\}$ from the cycle
\eqref{eq:cycle}, where $o_i$ is the peg omitted by move $i$ of the
three-peg transfer from $S$ to $D$ with spare peg $Z$. Then
\begin{equation}\label{eq:weak}
\begin{aligned}
 M_n(S,D;W)
   =\sum_{b,Y,\,UV=W}
     &M_m(S,Y;U\,\Omega_b(S,D,Y))\\[-2pt]
     {}\cdot{}&M_m(D,Y;\rev(V)\,\Omega_b(D,S,Y)).
\end{aligned}
\end{equation}
The cuts $UV=W$ must have $S$ in every letter of $U$ and $D$ in
every letter of $V$.

To prove \eqref{eq:weak}, use Lemma~\ref{lem:ten}. In the first half,
record the number of small moves preceding each large move. Large move $i$
is legal exactly when every small disk is on $Y$ or $o_i$.
These records are precisely the marks for
$\Omega_b$. Equal times insert a run of large moves in their prescribed
order. Read the other half backwards with $S,D$ exchanged.

No mark of $W$ can occur from just after the first large move to just
before the last. Indeed, throughout this interval the large disks occupy
at least two pegs, since an intermediate full tower would contradict
minimality of their transfer. Disk $m$ must leave $S$ before the first
large move, and its only move in the first small transfer takes it
directly to $Y$. By reversal it stays there until after the last large
move. Thus at least three pegs are occupied. The marks of $W$ therefore
split uniquely into $U$ before the first large move and $V$ after the
last. A mark immediately before the first insertion may share its
projected time with that insertion, as the weak inequalities allow.

Conversely the two marked transfers prescribe all insertions, the central
move of the largest disk, and all marks of $W$. The resulting transfer
is legal and has minimum length by \eqref{eq:fs}. Its central
configuration recovers $Y$ as the peg holding the smallest disk and
$m$ as the largest label there. Projection then recovers both marked
transfers, proving the identity.

\step{Five counts.}
Let $[P;A,B,C]_r$ be the first $r$ letters of the cycle
$\{P,A\},\{P,B\},\{P,C\}$. Put $c_n=1+\nu(n-1)$ for $n\ge1$.
Name the auxiliary pegs $a,e$ and choose any permutation $(i,j,h)$ of
$(D,a,e)$. Set
\[
 L=\rev([S;i,j,h]_u),\qquad R=[D;a,e,S]_r .
\]
For $n\ge6$ write $V_n=(P_4(n),t_n,x_n,y_n,z_n)$. We show that the
four auxiliary counts can be defined independently of $u,r\ge c_n$ by
\begin{equation}\label{eq:five}
 M_n(S,D;R)=t_n,\qquad
 M_n(S,D;LR)=
 \begin{cases}
 x_n & i=D,\\
 y_n & i=a,\\
 z_n & i=e .
 \end{cases}
\end{equation}
Thus only the last letter of $L$ matters once $R$ is fixed.

\step{Initial rows.}
The four rows needed for the induction are
\[
\begin{array}{r|rrrrr}
 n&P_4(n)&t_n&x_n&y_n&z_n\\ \hline
 6&18&33&88&61&60\\
 7&2468&6085&18784&16529&13500\\
 8&11698&27776&93240&71116&60792\\
 9&11426&26405&93720&65265&56792
\end{array}
\]
The Lean kernel verifies these rows by the following finite recursion.
Encode each board as an $n$-digit base-four integer. Starting from
the target board, compute the sets of boards that can reach it in
exactly $t$ moves, for $0\le t\le T_4(n)$. To form the next set,
take all legal neighbors of the current set. Reversibility proves the
recursion, and a bit vector with $4^n$ positions stores each set.

Start at the source with $T_4(n)$ moves remaining and the prescribed
word. At each board, either leave the word unchanged or consume its
first letter if it contains all occupied pegs. After consuming a
letter, repeat at the same board. When leaving the board, sum over
legal moves whose successors can reach the target in the remaining
time. With no moves left, accept precisely at the target with the
empty word, allowing the same letter consumption rule there. The
choices correspond bijectively to weakly increasing mark times.
Evaluate the empty word, $R$, and $LR$ for all orders at $u=r=c_n$.

For each order we also check the counts for $R$ alone and for $L$
alone at lengths $c_n$ and $c_n+1$. In each case the two counts agree.
Every marking of $R$ of length $c_n$ extends by placing the next letter
at the final time. Equality of counts forces that time for every
extension, and weak ordering forces the same time for all later letters.
Likewise, each extra letter prepended to $L$ must occur at time zero.
These restrictions also hold for $LR$, since deleting either block
leaves a marking of the other. This proves \eqref{eq:five} for the
initial rows.

\step{Induction.}
Let $n\ge10$ and $k=\nu(n)$. For each split, $6\le m\le\Delta_k$.
At $n=\Delta_k$ we have $m=\Delta_{k-1}$. Hence
\[
 c_m\le c_n-1,\qquad c_m\le k\le 2^{b-1}-1.
\]
We may therefore apply \eqref{eq:five} at size $m$ to either factor
of \eqref{eq:weak}, even if one letter is removed from $L$.

Fix $b\in\mathcal B_n$ and take $(t,x,y,z)=(t_m,x_m,y_m,z_m)$ for
$m=n-b$, exchanging $y,z$ if $b$ is odd. In the first factor a prefix before
$\Omega_b$ contributes $t$ if empty. If its last letter is $\{S,p\}$,
the count is $x,y,z$ according as $p=Y,D,Z$. This follows from
\eqref{eq:five} since the first two partners of $Y$ in $\Omega_b$
are $D,Z$ for even $b$ and $Z,D$ for odd $b$, by \eqref{eq:cycle}. The same rule holds
for the other factor with $S,D$ exchanged.

For $LR$ the cut $L\mid R$ is always allowed. The first letter of $R$
omits $S$, so a later cut is impossible. An earlier cut is possible
only for $i=D$, and moves exactly the letter $\{S,D\}$ to the start
of $R$. This is the preceding letter of its cycle, so the reversed
word in the second factor still has the required form. For the
ordinary cut the products are
\[
\begin{array}{c|cc}
 \text{word}&Y=a&Y=e\\ \hline
 \varnothing&t^2&t^2\\
 R&tx&tz\\
 LR,\ i=D&yx&yz\\
 LR,\ i=a&x^2&z^2\\
 LR,\ i=e&zx&xz
\end{array}
\]
For the extra cut the second factor is $y$ and the first takes the
values $x,z$ in some order as $Y$ varies. The extra contribution is
therefore $y(x+z)$, independent of the order of $j,h$. Summing the
products over $Y$ and then $b$ proves \eqref{eq:five} and gives
\begin{equation}\label{eq:rows}
 V_n=\sum_{b\in\mathcal B_n}\Phi_b(V_{n-b}),\qquad
 \Phi_b(V_m)=\bigl(2t^2,\ t(x+z),\ 2y(x+z),\ x^2+z^2,\ 2xz\bigr)
\end{equation}
with the parity convention above. For example, at $n=10$ the only
choice is $b=4$, so the first component is $2t_6^2=2\cdot33^2=2178$.
At $n=11$ the two choices $b=4,5$ give
$2(t_7^2+t_6^2)=74056628$. These values and the initial counts
for $6\le n\le9$ agree with Behrstock's table~\cite{oeis}.

\section{Determining the two constants}\label{sec:truncation}

Define
\begin{equation}\label{eq:ratios}
 A_k=\frac{\lgp P_4(\Delta_k)}{2^k},\qquad
 C_k=\frac{\displaystyle\max_{\Delta_k\le n\le\Delta_{k+1}}\lgp P_4(n)}{2^k}.
\end{equation}
We construct $A$ and $C$ as the limits of these sequences.
Let $Q_k$ denote either $P_4(\Delta_k)$ or the maximum of $P_4(n)$
over the closed stage $[\Delta_k,\Delta_{k+1}]$. For $0\le i\le k+1$,
concatenating two optimal small transfers with the three-peg transfer
in \eqref{eq:split} gives
\begin{equation}\label{eq:advance}
 P_4(\Delta_{k+1}+i+\eta)\ge P_4(\Delta_k+i)^2,\qquad \eta\in\{0,1\}.
\end{equation}
Indeed, all choices of the two small transfers give distinct solutions.
Thus $Q_{k+1}\ge Q_k^2$ and both normalized sequences are nondecreasing.

\step{Controlling the auxiliary counts.}
For $k\ge3$ and $\Delta_k\le n\le\Delta_{k+1}$ we claim
\begin{equation}\label{eq:aux}
 t_n\le 2^k P_4(n),\qquad \max(x_n,y_n,z_n)\le 2^k t_n.
\end{equation}
The four initial rows and the single update at $n=10$ give the claim
for $k=3$. For $k\ge4$ every contributing row $m$ lies in stage $k-1$,
including at the shared right endpoint, where $m=\Delta_k$.
Put $D'=2^{k-1}$. By induction $x,y,z\le D't$ even after the parity swap.
Each summand of \eqref{eq:rows} satisfies
\[
 t(x+z)\le D'(2t^2),\qquad
 \max\{2y(x+z),\,x^2+z^2,\,2xz\}\le 2D'\,t(x+z).
\]
Addition proves \eqref{eq:aux}.

There are at most two summands, and the left endpoint uses only the
previous left endpoint. Applying \eqref{eq:aux} in stage $k-1$ gives
\[
 Q_{k-1}^2\le Q_k\le 4(2^{k-1}Q_{k-1})^2=2^{2k}Q_{k-1}^2
 \qquad(k\ge4).
\]
Consequently $L_k=2^{-k}\lgp Q_k$ has a finite limit $L$ and
\[
 0\le L-L_k\le\sum_{j>k}2j\,2^{-j}=\frac{2(k+2)}{2^k}\qquad(k\ge3).
\]
Write $A=\lim_k A_k$ and $C=\lim_k C_k$.

\step{Certifying the decimal intervals.}
Put $v_{k,r}=V_{\Delta_k+r}$ for $0\le r\le k+1$, taking
zero outside this range. For $k\ge3$, the recurrence on a whole stage is
\[
 v_{k+1,r}=(G_kv_k)_r
   :=\Phi_{k+1}(v_{k,r})+\Phi_{k+2}(v_{k,r-1}),\qquad 0\le r\le k+2.
\]
The two ends use just one summand each. For $A$ we retain only $r=0$
at every stage. For $C$ we keep the full array, including both ends.
The last row of stage 3 is $V_{10}=\Phi_4(V_6)$.

Start with $e_3=0$ and $B^-_3=B^+_3=v_3$. At each step choose any integer
$s\ge0$ and set, componentwise,
\[
 e_{k+1}=2e_k+s,\qquad
 B^-_{k+1}=\left\lfloor G_kB^-_k/2^s\right\rfloor,\qquad
 B^+_{k+1}=\left\lceil G_kB^+_k/2^s\right\rceil.
\]
Every component of $G_k$ is a homogeneous quadratic with nonnegative
coefficients. Thus $2^{e_k}B^-_k\le v_k\le 2^{e_k}B^+_k$ implies the same
inequalities at $k+1$. To keep the integers small we take the least
$s$ for which every retained entry of $G_kB^+_k$ is less than $2^{27+s}$.

Let $\ell,u$ be the largest first components of $B^-_k,B^+_k$ among the
retained rows. If $2^b\le\ell\le u\le2^{b+1}$, the corresponding limit
$D\in\{A,C\}$ satisfies
\begin{equation}\label{eq:digits}
 \frac{e_k+b}{2^k}\le D\le
 \frac{e_k+b+1+2(k+2)}{2^k}.
\end{equation}
Starting at $k=3$, the 24 updates give
\[
\begin{array}{c|r|rr|c|r}
 D & e_{27} & \ell & u & b & e_{27}+b\\ \hline
 A & 127252818 & 151 & 162 & 7 & 127252825\\
 C & 308902521 &  64 &  87 & 6 & 308902527
\end{array}
\]
Adding 59 to the last column gives the upper numerators in
\eqref{eq:digits}. Cross-multiplication proves the stated decimal
bounds in Theorem~\ref{thm:main}. The Lean kernel
checks the integer inequalities for these shifts.

\section{Universality of the two limits}\label{sec:limits}

For the next two steps fix $p\ge5$ and put $q=p-1$.

\step{How far can the two groups interleave?}
In Lemma~\ref{lem:struct}, call $[m]$ the small disks and the remaining
$b=n-m$ disks the large disks. Consider the shortest transfer of $[m]$ to
$Y$ obtained by projection. Until the transfer is complete, let $h$ be
the largest small disk outside $Y$. All small disks larger than $h$ are
already on $Y$ and stay there, since we could delete any subsequent moves
of those disks. The next move of $h$ takes it directly to $Y$. Indeed,
if it moved between two other pegs, these pegs would contain no small
disk except $h$ at the time of the move. Omitting the move and swapping
the names of the two pegs throughout the remaining projected path would
shorten the transfer.

The large-disk moves made before $[m]$ reaches $Y$ form a prefix of
the shortest transfer on $q=p-1$ pegs. The value of $h$ drops whenever
$h$ moves, so this prefix splits into at most $m$ intervals. Throughout
each interval, $h$ blocks a fixed one of the $q$ pegs.

Suppose $d>0$ distinct large disks move in the prefix. They are the
$d$ smallest in their group. The other large disks remain fixed and
impose no restriction on them. Thus the prefix is shortest between its
endpoints even after projection onto these $d$ disks, since a shorter
path could replace it in the $q$-peg transfer. By Section~\ref{sec:dist},
its length $t$ is at most $d(T_q(d)+1)$, since one endpoint is a tower.

Add a tower of $d$ still smaller disks. Place it initially on a peg
different from the one blocked in the first interval, then transfer it to
the blocked peg. Whenever the blocked peg changes, move the added tower
to the new one. During each interval the original moves avoid this peg,
so the resulting path is legal. The initial transfer moves every added
disk, and the prefix moves each of the $d$ active disks. Projecting onto
these $2d$ disks and applying \eqref{eq:gamma} gives
\[
 T_q(2d)\le 4\bigl(t+mT_q(d)\bigr)
 \le 4(d+m)(T_q(d)+1).
\]
By \eqref{eq:scale}, the ratio $T_q(2d)/(T_q(d)+1)$ grows at least as
$2^{\Omega_q(d^{1/(q-2)})}$. Hence $d=O_p((1+\lgp n)^{q-2})$. A second
application of \eqref{eq:scale} bounds $t$ by a polynomial in $n$.
The case $d=0$ is immediate. Reversing the solution gives the same bound
for the suffix that interleaves with the final small-disk transfer.

\step{The logarithm of the count.}
Fix the split, the auxiliary peg and the three projected transfers.
Record the positions of the large moves in the prefix and suffix,
counting from the start and end of the solution, respectively.
These lists recover the order of moves. Read from each end until the
corresponding small transfer has made $T_p(m)$ moves, inserting the
recorded large moves at their stated positions. All remaining moves
belong to the large transfer. Each position takes $O_p(k+1)$ bits by
\eqref{eq:scale}. Since $n$ is polynomially bounded in $k$, the entire
record, including the split, peg and list lengths, takes at most
$\poly(k)$ bits.

Conversely, for any fixed optimal split and auxiliary peg, choose the
three transfers independently and concatenate them in the order small,
large, small. Distinct choices yield distinct shortest solutions. Thus
\begin{equation}\label{eq:count}
 0\le F_p(n)-\max_{u\text{ satisfying }\eqref{eq:split}}
 \{2F_p(u)+F_q(n-u)\}\le \poly(k).
\end{equation}
Increasing the polynomial's constant term covers the finitely many
small $n$ outside Lemma~\ref{lem:struct}. For every $p\ge4$ define the arrays
\[
 g_{p,k}(r)=2^{-k}F_p(N_p(k)+r),\qquad 0\le r\le W_p(k).
\]
We include both endpoints, so the right endpoint value is twice the
left endpoint value of the next stage. For $p\ge5$, dividing \eqref{eq:count} by
$2^k$ and using \eqref{eq:split} gives, for $k\ge1$,
\begin{equation}\label{eq:max}
 0\le g_{p,k}(r)-\max_{i+j=r}\{g_{p,k-1}(i)+g_{q,k}(j)\}
                   \le 2^{-k}\poly(k).
\end{equation}
Each index ranges over the domain of its array.

\step{Propagation across peg counts.}
For $p\ge4$, set
\[
 D_{p,k}=\binom{k+p-4}{p-4},\qquad
 h_{p,k}(r)=\frac{g_{p,k}(r)}{D_{p,k}},\qquad
 \frac{W_p(k)}{D_{p,k}}=\frac{k+p-3}{p-3}.
\]
In particular $D_{4,k}=1$. For $p\ge5$, iterating \eqref{eq:max}
at fixed $p$ gives
\begin{equation}\label{eq:sum}
 g_{p,k}(r)=
 \max_{\substack{\sum_{j=0}^k t_j=r\\0\le t_j\le W_{p-1}(j)}}
 \sum_{j=0}^k g_{p-1,j}(t_j)+O_p(1).
\end{equation}
Indeed, both stage-zero arrays vanish at offsets $0,1$. The errors are
summable, and each feasible allocation yields admissible intermediate
offsets by summation. Pascal's identity gives
\[
 W_p(k)=\sum_{j=0}^k W_{p-1}(j),\qquad
 D_{p,k}=\sum_{j=0}^k D_{p-1,j}.
\]
Dividing \eqref{eq:sum} by $D_{p,k}$ thus gives a maximum of weighted
averages with an error tending to zero. The lower inequality holds
without any error, by concatenation. Any fixed initial set of stages
has vanishing total weight. At offset zero all $t_j$ must be zero.
Starting with \eqref{eq:ratios}, induction on $p$ now gives
\begin{equation}\label{eq:extrema}
 h_{p,k}(0)\longrightarrow A,\qquad
 \max_r h_{p,k}(r)\le C+o(1).
\end{equation}

Fix a four-peg stage $J$ and an offset $i\in[0,J+1]$, and let
$l=J+1-i$. We claim that uniformly over the indicated offsets,
\begin{equation}\label{eq:band}
 h_{p,k}(r)\ge g_{4,J}(i)-o(1)
 \quad\text{if}\quad
 iD_{p,k}\le r\le W_p(k)-lD_{p,k}.
\end{equation}
For $p=4$, \eqref{eq:advance} propagates the value at $i$ to every
offset from $i$ through $i+k-J$. Suppose the claim holds for $p-1$.
For each sufficiently late stage $j$ restrict $t_j$ in \eqref{eq:sum}
to the interval in \eqref{eq:band} for $p-1,j$. It is nonempty since
$W_{p-1}(j)/D_{p-1,j}\to\infty$. Use the whole range at earlier stages.
The sum of the lower endpoints is at most $iD_{p,k}$, and the sum of
the upper endpoints is at least $W_p(k)-lD_{p,k}$. Integer intervals
attain every intermediate sum. The weighted lower bounds therefore give
\eqref{eq:band}, since the weighted average of the errors tends to zero.

\step{Normalization.}
Write $\alpha=r/W_p(k)$. Uniformly over the stage,
\[
 (p-2)!\,n=k^{p-2}+(p-2)\bigl((p-3)/2+\alpha\bigr)k^{p-3}
             +O_p(k^{p-4}).
\]
Thus $x=k+(p-3)/2+\alpha+O_p(k^{-1})$ and
$f_p(n)=2^k D_{p,k}2^\alpha(1+O_p(k^{-1}))$.
It remains to bound $2^{-\alpha}h_{p,k}(r)$.

For fixed $J$, eventually $W_p(k)\ge2(J+1)D_{p,k}$.
For $r<(J+1)D_{p,k}$, we have $\alpha=o(1)$ and \eqref{eq:band}
with $i=0$ gives the lower bound $A_J-o(1)$. For the other offsets,
take $i=J+1$. This gives $h_{p,k}(r)\ge 2A_{J+1}-o(1)$, and
$2^\alpha\le2$. Letting $J\to\infty$ proves the lower bound $A$
for the lower limit. Equality follows at $r=0$ by \eqref{eq:extrema}.

The upper limit is at most $C$ by \eqref{eq:extrema}. For each fixed
$J$, choose $i$ attaining $C_J$ and use $r=iD_{p,k}$ in \eqref{eq:band}.
Then $\alpha\to0$, so the upper limit is at least $C_J$. Letting
$J\to\infty$ proves equality and completes Theorem~\ref{thm:main}.\pfend

\step{Formal verification.}
The Lean theorem \texttt{Hanoi.main\_theorem} proves both limit
identities on the stage scale and both decimal intervals for the same
constants. The proof includes the path decompositions, the four initial
rows and the counting argument. It uses strict rational comparisons
with $\floor{\lgp P_p(n)}$ normalized by $2^kD_{p,k}2^\alpha$.
For a rational threshold $a/b$ with $b>0$, the lower-limit test asks
whether some rational $c/d>a/b$ is exceeded at every offset of every
sufficiently late stage. The upper-limit test asks whether some such
$c/d$ is exceeded at some offset in arbitrarily late stages.
The closed stages cover all disk counts, and each count belongs to
at most two stages. Rounding changes the ratio by at most $2^{-k}$.
The uniform expansion above converts the stage scale to $f_p(n)$.

\step{Use of AI.}
OpenAI Codex drafted most of the manuscript and assisted with the Lean
formalization and verification. The author has checked and understood
parts of the argument.

\appendix
\small
\numberwithin{equation}{section}
\numberwithin{lemma}{section}
\section{The four-peg decomposition from ten disks onward}\label{sec:4}

Lemma~\ref{lem:struct} gives no explicit starting point for the counting
recurrence. We now prove its conclusion for four pegs and every
$n\ge10$. Write $T=T_4$, $H=H_4$, and set
\[
 w_i=2^{\nu(i-1)},\qquad w(E)=\sum_{i\in E}w_i.
\]
By \eqref{eq:diff}, $w([t])=T(t)$ and
$T(\Delta_j+r)=1+(j+r-1)2^j$ for $0\le r\le j+1$.

\step{Bousch's lower bound.}
With disk labels starting at one, define
\[
 \Psi_l(E)=(1-l)2^l-1+\sum_{i\in E}\min(w_i,2^l),\qquad
 \Psi(E)=\max_{l\in\mathbb Z_{\ge0}}\Psi_l(E).
\]
If all disks of $E$ occupy one peg in a configuration, and that peg
and one other peg are empty in a second configuration, then the distance
between the configurations is at least $\Psi(E)$. This follows from
the bound for the entire peg since $\Psi$ is monotone under inclusion.
We also have
\begin{equation}\label{eq:bousch}
 \Psi([t])=H(t),\qquad \Psi(A')+\Psi(B')\ge (T(|A'\cup B'|+3)-5)/4.
\end{equation}
These results are due to Bousch~\cite[Theorem 2.9 and Lemmas 2.2 and 2.8]{bousch}.
See also the journal version of Grosu~\cite[Theorem~8 and Lemmas~9 and~11]{grosu}.
We retain the capped weights in the proof of Bousch's Lemma~2.5.
For $t\ge1$ and $s=\nu(t)$, substitution gives $\Psi_{s-1}([t])=H(t)$.
Hence
\begin{equation}\label{eq:drop}
 \Psi([t]\setminus U)\ge H(t)-\sum_{i\in U}\min(w_i,2^{s-1})
                    \ge H(t)-w(U)\qquad(U\subseteq[t]).
\end{equation}
Equality between the two extremes requires $U\subseteq[\Delta_s]$.
The bound by $H(t)-w(U)$ also holds for $t=0$.

\begin{lemma}\label{lem:marks}
Consider a path on $[t]$ that starts with peg $3$ and one other peg
empty and ends with a nonempty set $V$ on peg $1$ and all remaining
disks on peg $3$. Suppose its length is $H(t)-w(V)$. Mark configurations
at strictly increasing times such that at mark $i$ all disks lie on
pegs $\{3,a_i\}$ and the labels $a_i$ follow a fixed cyclic order
through $0,1,2$. Then there are at most $\nu(t)$ marks.
\end{lemma}
\noindent{\sffamily\bfseries Proof.}\quad
Put $s=\nu(t)$. By \eqref{eq:drop}, the path is shortest even when we
allow any initial configuration satisfying the empty-peg condition.
Moreover, $V\subseteq[\Delta_s]$. If $U$ is the set outside peg $3$ at
any time, reaching that configuration takes at least $H(t)-w(U)$ moves.
Thus $w(U)\ge w(V)>0$, so each mark has a unique label.

The largest disk outside peg $3$ cannot move between two pegs other
than $3$. At such a move it would be the only disk on those two pegs.
Swapping their names throughout the preceding path and omitting that
move would shorten the path while preserving the initial condition.
Also, if all disks above a given label are on peg $3$ both at some
time and at the end, they stay there from that time on. Otherwise we
could delete all their subsequent moves.

We argue by induction on $t$, with no marks to consider if $t=0$.
Assume there is a mark, and let $U$ refer to the first one. Write
$d=\max U$ and $h=\max V$.

\step{Case $d>h$.}
All disks larger than $d$ stay on peg $3$ from the first mark on.
Disk $d$ moves directly to peg $3$ and stays there. The next mark
must follow this move because its label must differ from the first.
Split the path at the first mark and immediately before and after
the move of $d$. In the second part, the peg initially holding
$U\setminus\{d\}$ and peg $3$ are both clear of $[d-1]$ at the end.
They are still clear of $[d-1]$ at the start of the fourth part.
Apply \eqref{eq:drop} to the first part and to the projections of
the second and fourth parts onto $[d-1]$. The total length is at least
\[
 \begin{aligned}
 &H(t)-w(U)+H(d-1)-w([d]\setminus U)+1+H(d-1)-w(V)\\
 &\hspace{20mm}=H(t)-w(V),
 \end{aligned}
\]
where $2H(d-1)+1=w([d])$. Every bound is tight. Equality for the
first part gives $d\le\Delta_s$. The fourth part on $[d-1]$ satisfies
the hypotheses of the lemma. By induction there are at most
$\nu(d-1)\le s-1$ further marks.

\step{Case $d=h$.}
If $d$ moved to peg $3$, we could split at its first such move as
above. In the last part projected onto $[d-1]$, the final set outside
peg $3$ would be $V\setminus\{h\}$. This increases the lower bound
by $w_h$, a contradiction. Thus $d$ stays on its peg and only the
first mark is possible.

\step{Case $d<h$.}
All disks larger than $h$ stay on peg $3$. Disk $h$ moves once from
peg $3$ to peg $1$. Indeed, we could delete any excursion back to
peg $3$, and $h$ cannot move between two other pegs while it is the
largest disk outside peg $3$.

Suppose a mark with label $1$ occurs before this move, and let $U'$
be the set outside peg $3$ at that mark. Just before $h$ moves,
$[h-1]$ avoids pegs $1$ and $3$. Splitting at this mark and at the
move of $h$ as above gives a lower bound of
\[
 \begin{aligned}
 &H(t)-w(U')+H(h-1)-w([h-1]\setminus U')+1\\
 &\hspace{12mm}{}+H(h-1)-w(V\setminus\{h\})=H(t)-w(V)+2w_h,
 \end{aligned}
\]
a contradiction. By cyclicity there are at most two marks before $h$
moves and at most one afterwards. This suffices for $s\ge3$. For $s=1$
we cannot have $d<h\le1$. For $s=2$ we have $2\le h\le3$, so
$U\subseteq[2]$ and at most $w(U)-w(V)\le3-2=1$ moves remain after
the first mark. Disk $h$ must move, so $w(U)>w(V)$ and some disk of
$U\setminus V$ must also move, a contradiction.\pfend

\begin{lemma}\label{lem:ten}
For four pegs, the conclusion of Lemma~\ref{lem:struct} holds for
every $n\ge10$.
\end{lemma}
\noindent{\sffamily\bfseries Proof.}\quad
Label the source and destination pegs $0$ and $1$. Put $k=\nu(n)\ge4$
and $N=n-1$. During the $H(N)$ moves preceding the move of disk $n$,
we consider only the disks $[N]$. An empty peg in this first half
may still hold disk $n$.
Disk $N$ moves exactly once in this first half. Any excursion back to
peg $0$ could be deleted. For a move between two other pegs, swapping
their names throughout the preceding path would save that move and
preserve the starting tower. Call the peg receiving disk $N$ peg $2$,
and let $z$ be the configuration just after this move.

Peg $3$ must be used, since otherwise transferring $[N]$ to peg $2$
would require $2^N-1>H(N)$ moves. Let $m$ be the largest disk to visit
peg $3$ in the first half, and let $y$ be the configuration just after
its first arrival there. Disk $m$ stays there, since deleting its later
moves would still leave pegs $0$ and $1$ clear of $[N]$ at the end.
Write
\[
 t=m-1,\qquad K=N-m\ge1,\qquad b=K+1=n-m,\qquad u=\nu(N).
\]
Call the $K-1$ disks $m+1,\ldots,N-1$ the intermediate disks.
At $z$ they are all on peg $1$, since they avoid peg $3$ and must
clear pegs $0$ and $2$ for the move of $N$.

\step{Configuration $y$ precedes $z$.}
Suppose instead that $y$ follows $z$. At least $H(N-1)$ moves precede
the move of $N$, leaving at most $H(N)-H(N-1)=2^{u-1}$ moves including
that move. If $K\ge u$, the intermediate disks alone require at least
$2^{K-1}-1$ moves after $z$ to reach peg $2$ from peg $1$ on three
pegs. Adding the move of $N$ and the arrival of $m$ on peg $3$ exceeds
the remaining budget.

If $K<u$, then $t=N-K-1\ge\Delta_{u-1}$. At $y$, the disks $[t]$
occupy at most two of pegs $0,1,2$, since they avoid both peg $3$
and the peg from which $m$ just moved. Partition $[t]$ into a set $A'$
on peg $0$ or $2$ and a set $B'$ on a different peg, either $0$ or $1$.
Either set may be empty. At $z$, the disks $[t]$ avoid pegs $0$ and $2$,
and at the end of the first half they avoid pegs $0$ and $1$.
Applying Bousch's bound from $z$ to $y$ and then from $y$ to the end
of the first half, we find that the moves of $[t]$ alone number at least
\[
 \Psi(A')+\Psi(B')\ge H(t+2)/2-1\ge 2^{u-1}-1.
\]
The first inequality uses \eqref{eq:bousch} and \eqref{eq:half}.
The second uses $u\ge3$ and $H(\Delta_{u-1}+2)=(u+1)2^{u-2}$.
Adding the same two moves again yields a contradiction.

\step{Equality in the lower bounds.}
At $z$, let $A'$ consist of the disks of $[t]$ on peg $3$ and let $B'$
consist of all disks on peg $1$. Then $|A'\cup B'|=n-3$.
Count separately the moves of $[t]$ before $m$ first moves, the
arrival of $m$ on peg $3$, the moves of $[t]$ from $y$ to $z$, the
moves of intermediate disks up to $z$, the move of $N$, and all moves
after $z$ in the first half. These classes are disjoint. At $y$,
$[t]$ avoids peg $3$ and one other peg, so Bousch's bound applies to
the third class. It also applies to the last class since pegs $0$
and $1$ are cleared. Hence
\begin{equation}\label{eq:equal}
 \begin{aligned}
 H(N)&\ge H(t)+1+\Psi(A')+(2^{K-1}-1)+1+\Psi(B')\\
     &\ge H(t)+1+2^{K-1}+(T(n)-5)/4.
 \end{aligned}
\end{equation}
By \eqref{eq:half}, this implies $T(n)\ge2T(m)+2^b-1$.
The reverse inequality follows from \eqref{eq:fs}, so all bounds are
tight and $m$ is an optimal split. Only the arrival of $m$ on peg $3$
was counted among its moves, so it moved directly from peg $0$ to
peg $3$. Thus the intermediate disks could not move before $y$.

\step{Small disks remaining on peg $1$.}
Put $V=[t]\setminus A'$ and $s=\nu(t)$. Then
$B'=V\cup\{m+1,\ldots,N-1\}$. By \eqref{eq:split}, $b\in\{k,k+1\}$,
$\Delta_{k-1}\le m\le\Delta_k$, and hence $m\ge\Delta_{b-2}$ and
$1\le s\le k-1$. Each of the $b-2$ intermediate disks has weight at
least $2^{b-2}$, so
\[
 \Psi(B')\ge\Psi_{b-2}(B')
       =2^{b-2}-1+\sum_{v\in V}\min(w_v,2^{b-2}).
\]
Add this bound to \eqref{eq:drop} with $U=V$. Since $s-1\le b-2$,
the sum is at least $H(t)+2^{b-2}-1$. By equality in \eqref{eq:equal}
and $T(n)=2T(m)+2^b-1$, this is exactly $\Psi(A')+\Psi(B')$.
In particular, $\Psi(A')=\Psi_{s-1}(A')$.

At $z$ every disk of $V$ lies above the intermediate disks on peg $1$.
There is at least one such intermediate disk since $b\ge4$, and it
arrived after $y$. Thus every disk of $V$ moved between $y$ and $z$.
If some $v\in V$ exceeded $\Delta_s$, delete it from this path on
$[t]$ and decrease every larger label by one. This leaves all surviving
weights capped at $2^{s-1}$ unchanged. Since $v\notin A'$, the value
of $\Psi_{s-1}$ on the relabeled set $A'$ is unchanged as well.
The shorter path would violate this lower bound, which the original
path already attains. Hence $V\subseteq[\Delta_s]$, and the projection
onto $[t]$ from $y$ to $z$ has length $H(t)-w(V)$.

For a shortest three-peg transfer of $b$ disks from $S$ to $D$ with
spare peg $Z$, let $o_i$ be the peg unused by move $i$. The sequence
of these pegs repeats the cycle
\begin{equation}\label{eq:cycle}
 (Z,D,S)\quad (b\text{ odd}),\qquad
 (D,Z,S)\quad (b\text{ even}).
\end{equation}
This follows by induction from the three-peg recurrence. The first
and last transfers of $b-1$ disks use the orders $(S,Z,D)$ and
$(Z,D,S)$ for source, destination and spare. The central move leaves
$Z$ unused and occurs at position $2^{b-1}$, congruent to $1$ or $2$
modulo $3$ according as $b$ is odd or even.

By equality in \eqref{eq:equal}, the large disks make $2^{K-1}$ moves
from $y$ to $z$. They transfer the intermediate disks optimally from
peg $0$ to peg $1$ on three pegs and then move $N$ to peg $2$.
This is the prefix of the three-peg solution for $b$ disks from peg $0$
to peg $1$. During each such move, $[t]$ is confined to peg $3$ and
the unused peg $o_i$. If $V$ is nonempty, the projected path on $[t]$
therefore has a mark at each of these moves. Consecutive marks occur
at distinct projected times because their labels differ by
\eqref{eq:cycle} and some disk always lies outside peg $3$, as in
the proof of Lemma~\ref{lem:marks}. That lemma gives $2^{K-1}\le s$,
contradicting $2^{K-1}\ge2^{k-2}>k-1\ge s$. Hence $V$ is empty.
At $z$ all of $[m]$ is on peg $3$. The equality argument at the
start of the proof of Lemma~\ref{lem:struct} now applies. Reversing
the second half gives the same split, since the peg containing disk
$1$ when disk $n$ moves identifies the small tower and hence its
size.\pfend

\end{document}